\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Graham's triangle conjecture is false for congruent copies: monochromatic right triangles in every 3-colouring of the plane}, pdfauthor={Peter Graham}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\av}{\operatorname{Avg}}
\newcommand{\clip}{\operatorname{clip}}

\newcommand{\ep}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\rot}{\operatorname{Rot}}
\title{Graham's triangle conjecture is false for congruent copies:\\ monochromatic right triangles\\ in every 3-colouring of the plane}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
In 1991 Ronald Graham conjectured that for every triangle some three-coloring of the plane contains no monochromatic congruent copy of it.
We disprove this: for every sufficiently large real $H$, every three-coloring of the plane contains a monochromatic congruent copy, possibly reflected, of the right triangle with legs $1$ and $H$.
If only rotations and translations are allowed, we prove for such $H$ that every Lebesgue-measurable three-coloring has a positive measure of monochromatic copies; to our knowledge, the question for arbitrary colorings remains open.
Using work of OpenAI, Plasma AI and Cr-Chromium-24, we turn a coloring with no monochromatic copy into a random coloring of a countable dense set of points in which the colors at any two distinct points are independent given the local color probabilities.
Comparing the four right triangles in a $1 \times H$ rectangle, we then choose one color per point from these probabilities so that no triangle becomes monochromatic, and obtain a Borel coloring of the plane whose monochromatic copies form a set of measure zero, contradicting the measurable case.
Lean checks the main theorem, including the required case of the rearrangement inequality of Christ and Iliopoulou.

This work has not yet been reviewed by experts. The proofs, Lean formalization, checks and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
Given a triangle, can one color the plane with three colors so that no
congruent copy of it is monochromatic? The coloring may depend on the triangle.
Ronald Graham conjectured in 1991 that one always can
\cite[p.~619, Conjecture~45.3]{Soifer}. We show that the conjecture is
false: the answer is no for every right triangle with legs $1$ and $H$
when $H$ is large.

Identify the plane with $\C$.

\begin{theorem}\label{thm:main}
There exists $H_0\ge1$ such that for every real $H>H_0$, every
three-coloring of the plane contains a monochromatic congruent copy of
the right triangle with legs $1$ and $H$. Explicitly, for every
$c:\C\to\{1,2,3\}$ there are $x,t\in\C$, $|t|=1$, and $\sigma\in\{-1,1\}$ with
\[
 c(x)=c(x+t)=c(x+\sigma iHt).
\]
\end{theorem}

\noindent\emph{Congruent copies.}
The right angle is at $x$, and $\sigma$ distinguishes the mirror images.
The vectors $t$ and $\sigma iHt$ are perpendicular with lengths $1,H$.
Conversely, for any congruent copy with leg vectors $t,w$ of lengths
$1,H$, we have $2t\cdot w=1+H^2-|t-w|^2=0$, so $w=\pm iHt$.

As in Soifer's formulation, we allow reflections, and our proof uses them.
The Open Problems Project \cite{TOPP} also speaks of ``congruent copies''
moved by rigid motions. Graham's later statement
\cite[Conjecture~1]{Graham} mentions only rotations and translations.
With only these motions we prove the result for Lebesgue-measurable colorings (Lemma~\ref{lem:meas}).
To our knowledge, that version remains open for arbitrary colorings.

The closest earlier result, Bóna and Tóth's 1996 theorem \cite{BT}, guarantees a monochromatic copy of
every right triangle in every three-coloring of $\R^3$. This does not settle the question in the plane.
In the plane, Aichholzer and Perz \cite{AP} allow reflections and give three-colorings for a region of triangle shapes
including triangles close to equilateral. Mundinger, Zimmer, Kiem, Spiegel and Pokutta \cite[Section~4.4]{M}
extend the range of colorings by parallel stripes by varying the widths. Numerical experiments in that study
also give evidence against Graham's conjecture for triangles with one short side.
We study the right-angled case of this regime, scaling the legs to $1$ and $H$ with $H$ large.

\paragraph{How the proof works.}
Take first a measurable coloring. A small rotation of the triangle about
its right angle moves the far vertex $H$ times as far as the near one, so
the density of a color in disks of radius $Hr$ around the far vertex is
linked to its densities in disks of radius $r$ around the two
near vertices. The rearrangement theorem of Christ and Iliopoulou
\cite[Theorem~1.5]{CI} makes this precise: if a color almost never occurs
at all three vertices, then at suitable radii $r$ typically one of its three densities is near
zero or their sum is at most about one. Applied to triangles whose
short legs are the edges of a small graph with no proper
three-coloring, this limits how the three colors can share the plane, and
comparing several scales gives a contradiction. The errors
vanish only as $H\to\infty$, so the argument needs $H$ large
(Section~2.1 and Appendices~A and~B).

To reduce the general case to this one, suppose a coloring avoids
monochromatic copies of both orientations. Restrict it to a countable dense
subfield of $\C$ containing $iH$ and average over
translations and rotations of the field. This gives a random coloring of
the field with an invariant law that still avoids the triangles. The
probability that $x$ and $y$ both have a given color is a continuous
function of $x-y$ plus an extra term that appears only when $x=y$, by
a rigidity theorem for invariant measures
(Lemma~\ref{lem:rigid}). At each point, nearby color frequencies converge
in mean square to local color probabilities. Since the extra term is
absent at distinct points, the colors there are independent given the
local probabilities (Appendix~D.1).

\paragraph{From pairs to triangles.}
Independence of pairs does not by itself force a monochromatic triple.
The four corners of a $1$-by-$H$ rectangle give four forbidden triangles,
two of each orientation. Using all four, we choose one color at each point
from its probabilities alone so that no forbidden triangle is
monochromatic. One case has to be excluded first, by a parity argument: a
color with probability exactly $1/2$ at all three vertices of a triangle.
Extending the chosen colors to the
plane gives a Borel coloring that contradicts the measurable case (Section~2.2 and Appendices~D and~E).

\paragraph{Prior work.}
OpenAI's proof that the plane is not five-colorable
\cite[Theorem~2.3]{OpenAI} gives rigidity for the field of algebraic
numbers: a rotation-invariant probability on the characters of its
additive group is Haar measure if it gives no mass to the characters
continuous in the usual topology of the plane. Plasma AI
\cite[Theorem~1.3]{Plasma} extended this to the algebraic closure of
$\Q(x)$ in $\C$ for every real $x$, and used it to prove that every
two-coloring of the plane contains a monochromatic congruent copy of
every non-equilateral triangle. Taking $x=H$ gives the field we need.
We extend the theorem to $F[i]$ for every countable real closed subfield $F$ of $\R$
(Lemma~\ref{lem:rigid}, proved in Appendix~C), with a different proof of
one algebraic step (Lemma~\ref{lem:span}).

Cr-Chromium-24, an author known by that GitHub account name, proved
conditional independence of pairs for random colorings of the algebraic
points in an AI-assisted note on six-colorings \cite[Sections~2--4]{Cr}.
The note uses parity on triples, together with a triangle and its
reflection in one side, to force the two opposite vertices to have the
same color. It also extends the chosen colors from the countable field
to the whole plane. We use all three ideas: conditional independence of
pairs, parity on triples and the extension to the plane.

Bass \cite[Sections~2 and~7]{Bass} transfers
two-color results for triangles with algebraic side ratios to arbitrary
colorings. Bass also illustrates the limits of pair independence with a random
four-coloring whose colors are uniform and independent in pairs, yet
which has no monochromatic three-term progression of step one.

\paragraph{The two main lemmas.}
Theorem~\ref{thm:main} follows from Lemmas~\ref{lem:meas}
and~\ref{lem:transfer} below, which use the following terms.
A placement is a pair $(x,t)$ with $|t|=1$. For sign $\sigma$ it is
monochromatic if $c(x)=c(x+t)=c(x+\sigma iHt)$. A coloring of a
subfield avoids both signs if it has no monochromatic placement of
either sign with $x,t$ in that subfield. Write $Z=iH$ and call $\sigma=1$
the plus sign. We measure placements by area in $x$ times uniform
probability in $t$.

\begin{lemma}[Measurable colorings]\label{lem:meas}
For all sufficiently large real $H$, every Lebesgue measurable three-coloring
has a positive measure of monochromatic placements with $\sigma=1$.
\end{lemma}
\begin{lemma}[Transfer]\label{lem:transfer}
Fix $H>1$ and let $F$ be the real closure of $\Q(H)$ in $\R$.
If a three-coloring of $F[i]$ avoids both signs,
there is a Borel three-coloring of $\C$ with a null set of monochromatic
placements for each sign.
\end{lemma}
See Section~2.2 and Appendices~C--E for the written proof of
Lemma~\ref{lem:transfer}. Section~2.1 proves Lemma~\ref{lem:meas}
from Lemma~\ref{lem:smooth} and a random tree (Appendices~A and~B).
Lean checks Lemmas~\ref{lem:meas} and~\ref{lem:smooth} in full.

\noindent\emph{The other orientation.}
Apply Lemma~\ref{lem:meas} to $z\mapsto c(\bar z)$. Conjugation sends
$(x,x+t,x+iHt)$ to $(\bar x,\bar x+\bar t,\bar x-iH\bar t)$
and preserves both area and uniform angular measure. Thus the minus
sign also gives a positive measure of monochromatic placements.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the threshold of Lemma~\ref{lem:meas}, increasing it to one if needed.
For any larger $H$ an avoiding coloring restricts to the field in
Lemma~\ref{lem:transfer}. The resulting Borel coloring contradicts
Lemma~\ref{lem:meas}.
\end{proof}

\noindent\emph{Finite witnesses.}
For $H>H_0$, the same contradiction from Lemmas~\ref{lem:meas}
and~\ref{lem:transfer} forces a copy in every three-coloring of $F[i]$.
Lemma~\ref{lem:extract} applied to these triangles gives a finite
subset with this property. Neither this set nor $H_0$ is explicit.

\section{Proofs of the measurable and transfer lemmas}
A measurable coloring can oscillate on scales arbitrarily small compared with $1/H$.
We follow the \emph{presence} of each color at scale $r$ (Section~2.1)
down to the first scale where one of the three presences becomes small.
An arbitrary coloring has no densities to start with. We replace it by random labels
that are independent in pairs given their local probabilities
(Section~2.2) but can still satisfy a deterministic constraint on triples.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93, every node/.style={font=\small}]
\draw[thick] (0,0) rectangle (4,1);
\draw[dashed] (0,1)--(4,0) (0,0)--(4,1);
\foreach \x/\y/\s/\p in {0/0/-/below,0/1/+/above,4/0/+/below,4/1/-/above}
{\fill (\x,\y) circle (1.8pt) node[\p] {$\s$};}
\node at (-.70,.5) {$|t|=1$}; \node at (2,-.25) {$|Z|=H$};
\begin{scope}[shift={(8,.5)},scale=1.25]
\pgfmathsetmacro{\a}{asin(1/(2*sqrt(3)))}
\coordinate (0) at (0,0);
\foreach \j/\b in {1/\a,4/-\a}{
\pgfmathtruncatemacro{\k}{\j+1}
\pgfmathtruncatemacro{\l}{\j+2}
\coordinate (\j) at ({\b+30}:1);
\coordinate (\k) at ({\b-30}:1);
\coordinate (\l) at (\b:{sqrt(3)});
\draw (0)--(\j)--(\l)--(\k)--cycle (\j)--(\k);}
\draw (3)--(6);
\foreach \j/\p/\dx in {0/left/0,1/above/0,2/below/2.5,3/right/0,4/above/2.5,5/below/0,6/right/0}
\fill (\j) circle (1.6pt) node[\p,xshift=\dx pt] {$v_{\j}$};
\end{scope}
\end{tikzpicture}
\caption{Left, a $1$-by-$H$ rectangle drawn for $H=4$. Each corner
is the right angle of one of four triangles with legs $1,H$. The signs
give their orientations and the dashed lines are the hypotenuses.
Right, the Moser spindle. Every drawn edge has length one.}
\label{fig:graph}
\end{figure}

\subsection{The first small presence}
Let $P_r f(x)$ be the average of $f$ on the disk of radius $r$ about
$x$, allowing wrapping on a torus. Put $p_r^c=P_r\ind_c$ for color $c$.
Fix a small $\delta>0$ and write $\clip$ for projection to $[0,1]$. Use
\[
 l(z)=\clip(z/\delta),\qquad
 g(z)=\clip((z-(1-\delta)/2)/\delta),\qquad
 e(z)=\clip((z-1+\delta)/\delta).
\]
The ramps $l,g,e$ measure, respectively, whether a color is present,
whether its density is near or above half and whether it is near one.
The \emph{presence} of color $c$ at scale $r$ is the local average of $l(p_r^c)$,
initially on a disk of radius $H^{1/10}$.
As $r$ tends to zero for fixed $H$, the three presences sum to one in
the limit. Thus some presence must fall to $2/5$ or less.

For $a,b,c\in[0,1]$ put $\Phi(a,b,c)=\min(a,b,c)(a+b+c-1)_+$.
On indicators it is positive precisely when all three are one. On
densities it vanishes exactly when one density is zero or the sum is at most one.
Suppose a color almost never occurs at all three vertices. By the next
lemma, its densities at scale $r$ at the two near vertices and $Hr$ at the
far one then approach the zero set of $\Phi$ in probability, provided there
is little Fourier energy at those scales.

\begin{lemma}[Unequal scales]\label{lem:smooth}
Consider a sequence of heights, radii and side lengths with $H\ge2$, $H\to\infty$, $0<r\le H^{-1/5}$
and $L>0$. We suppress the index, on which all the data below may depend, and take every limit along the sequence.
On the square torus
$(\R/L\Z)^2$ of side $L$, let $f_1,f_2,f_3$ be Borel measurable
functions into $[0,1]$. Set $D_1=D_2=1$, $D_3=H$.
The Fourier energy of $f_j$ in a band is the sum of $|\widehat f_j(\xi)|^2$
over the angular frequencies $\xi$ in it, with normalized area.
Suppose for every fixed $K>1$ and each $j$ the Fourier energy of $f_j$
on $1/K\le D_jr|\xi|\le K$ tends to zero. For independent uniform $x,t$
on the torus and unit circle respectively put $T=(T_1,T_2,T_3)=(x,x+t,x+Zt)$. Then
\[
 \E\Phi((f_j(T_j))_{j=1}^3)\to0
 \quad\Longrightarrow\quad
 \E\Phi(((P_{D_jr}f_j)(T_j))_{j=1}^3)\to0 .
\]
\end{lemma}
Appendix~\ref{sec:smooth} outlines the proof.
We apply the lemma to triangles with a unit edge of the
Moser spindle as their short leg. The spindle has no proper
three-coloring (Appendix~B.2). To handle averaged colors, we need a
bound on how often a given color has density near or above half.
If the presence of that color at the far vertex is at least $q$, then by
Lemma~\ref{lem:smooth} two positive weights at the near vertices sum to
at most $1-q$. The lower bounds $q=3/7$ and $q=2/5$ used below give
$\tau=1-q=4/7$ and $\tau=3/5$.

Give the vertices $v_i$ of the spindle in Figure~\ref{fig:graph} weights
$w_i\in[0,1]$. If adjacent positive weights sum to at most $\tau$, where $\tau=4/7$
or $3/5$, their total is at most $7\tau/2$, and for $\tau=3/5$ equality forces all weights to equal $3/10$
(Lemma~\ref{lem:spindle}).

Appendix~\ref{sec:scales} outlines how to locate the first scale at which
some presence is at most $2/5$ on an appreciable set and to construct the following finite random tree in a
limit of hypothetical counterexamples.

\paragraph{Limiting tree (Appendix~\ref{sec:scales}).}
Each node of the tree stands for a random point together with a scale.
Near a node lies a randomly rotated spindle, and the children of the node
are the far vertices of right triangles built on its edges. For each color
$c$, a node carries the presence $Q^c$, which is the local mean of $l$
applied to the density of $c$, and the corresponding mean $M^c$ of $g$.
A spindle vertex $v_i$ carries the weights $m_i,h_i,n_i$ of $c$, which are
limiting averages of $l,g,e$, applied to the same density, on a smaller
disk around $v_i$. Put
\[
 S_c=Q^c+\sum_{b\ne c}M^b-1 .
\]
If Lemma~\ref{lem:meas} fails, there is a random tree of depth three
carrying these quantities with the following properties, almost surely.
\begin{itemize}
\item[(i)] At the root some $Q^c\le2/5$. At every other node all $Q^c\ge2/5$.
\item[(ii)] Each node of depth less than three carries a spindle with each edge
oriented once and has one child per edge, at the far vertex of the right
triangle with this edge as unit leg.
\item[(iii)] Conditional on the values of all $Q^b$ and $M^b$ at the node, each $m_i$ has mean $Q^c$
and each $h_i$ has mean $M^c$.
\item[(iv)] For each color $c$ and each oriented edge $ik$, let $Q'$ be the
presence of $c$ at the child on $ik$. Then
$\Phi(h_i,h_k,Q')=\Phi(n_i,m_k,Q')=0$.
\item[(v)] All $S_c$ are nonnegative. Each difference $h_i-n_i$ is
nonnegative and, under the conditioning in (iii), has mean at most $\sum_b S_b$.
\end{itemize}
Appendix~B.3 gives the reasons.

\begin{proof}[Proof of Lemma~\ref{lem:meas}]
Consider a node with children. By (iv), two positive weights $h_i,h_k$ at
adjacent vertices satisfy $h_i+h_k\le1-Q'$, which is at most $3/5$ by (i).
The spindle bound and (iii) then give $M^c\le3/10$ for each color.
Whenever $M^c=3/10$, the equality case makes all seven weights $h_i$ equal
to $3/10$ almost surely, so $Q'=2/5$ at every child.

At the root some color $c$ has $Q^c\le2/5$. Since $S_c\ge0$, the other two
colors have $M^b=3/10$, and therefore have presence $2/5$ at every child.
At depth one two presences thus equal $2/5$. Applying $S_c\ge0$ to each of
these two colors gives $M^b=3/10$ for all three colors, so all presences
at depth two equal $2/5$. At depth two the same inequality again gives
$M^b=3/10$ for all three colors. All three $S_c$ vanish there, so $n_i=h_i=3/10$ by (v),
and $Q'=2/5$ at every child. The second constraint in (iv) now gives
$m_k\le3/10$. This contradicts (iii), by which $m_k$ has conditional mean
$Q^c=2/5$.
\end{proof}

\subsection{From pairs to triples}
Write $E=F[i]$ and let $\mathcal U$ be its group of unit vectors. We normalize
Haar measure on compact groups to have mass one. Characters of
the additive group $E$ are homomorphisms to the unit circle, with $E$
discrete. We call a character \emph{ordinary continuous} if it is
continuous for the topology that $E$ inherits from $\C$.

\begin{lemma}[Spectral rigidity]\label{lem:rigid}
For any countable real closed subfield $F$ of $\R$, a $\mathcal U$-invariant
probability on the compact dual of the discrete additive group $E$
giving zero mass to ordinary continuous characters is Haar measure.
\end{lemma}

For the real algebraic numbers this is OpenAI's theorem, and for the field
of Lemma~\ref{lem:transfer} it is Plasma AI's (Section~1).
Appendix~\ref{sec:rigid} proves the general case, following OpenAI's
argument with finite interpolation in place of the number field step.

Lemma~\ref{lem:rigid} splits each color's correlations into a continuous
part and a diagonal term, a decomposition related to
Hoff, Hu and Liu \cite[Lemma~13]{HHL}. This gives the following law.

\paragraph{Conditional law (Appendix~\ref{sec:pair}).}
We call the points of $E$ sites. Suppose a three-coloring of $E$ avoids
both signs, as in Lemma~\ref{lem:transfer}. Then there are a random
three-coloring of $E$ and random probability vectors $p(x)$, $x\in E$,
giving the local probabilities of the three colors at $x$ (averages as in
Appendix~D.1), with the following properties.
\begin{itemize}
\item[(a)] Conditional on the whole family $(p(z))_{z\in E}$, the colors at any two distinct sites $x,y$ are
independent with the respective laws $p(x)$ and $p(y)$.
\item[(b)] Almost surely no placement in $E$ is monochromatic for either sign.
\item[(c)] All $p(x)$ have the same law, and $p(x)$ varies continuously with $x$ in mean square.
\item[(d)] Almost surely no color has probability $1/2$ at all three sites of
any placement in $E$ (equation~\eqref{eq:half} and invariance).
\end{itemize}
In the exceptional case in (d), pair independence and avoidance
force even parity of the three indicators. Nearby triangles then give
incompatible equations in characteristic two (Appendix~D.2).

\begin{proof}[Proof of Lemma~\ref{lem:transfer}]
Fix the family $(p(x))_{x\in E}$ outside the common null set in (a), (b) and (d).
By (b), each $1$-by-$H$ rectangle in $E$ forbids all four monochromatic
triples, two for each sign (Figure~\ref{fig:graph}, left).
We now choose a color at each site from $p(x)$ alone, so that no three
corners of any such rectangle share a chosen color. Two configurations
dictate the rule (Appendix~\ref{sec:round}). Two diagonal corners can
both have probabilities $2/5,2/5,1/5$ in some order, and then the least probable color
is safe. One corner can have all its probabilities in $[1/4,1/2)$
while two others take the first color in the order. Fix an order of the
colors. Choose the first color of probability at
least $1/2$ if one exists. Otherwise choose a least probable color
if its probability is below $1/4$, breaking ties by order. In all
remaining cases choose the second color.

The rule works because of the following fact. Suppose all three colors at one corner have positive
probability. Condition on that corner having color $c$. At most one
other corner has color $c$, since any three
corners form a forbidden triangle. By (a), conditioning on this corner
does not change the probabilities at each of the others, so their
probabilities of $c$ sum to at most one. The nine probabilities at the
other three corners total three, so equality holds for each $c$. Thus
exactly one other corner repeats the color.
Appendix~\ref{sec:round} uses this fact on adjacent rectangles
to prove that the rounding avoids every forbidden triple.

By (c) the probability vectors have a common law and are continuous
in mean square. Approximating the three Borel decision indicators by
continuous functions in that law gives the same continuity for the
rounded colors. Appendix~\ref{sec:round} extends them to the plane and
applies Fubini to obtain the asserted coloring.
\end{proof}

\section{Verification and reproducibility}
Lean proves Theorem~\ref{thm:main} as \texttt{Graham.Full.monochromatic}.
It states that there is $H_0\ge1$ such that for every real $H>H_0$ and every map $c$ from
$\C$ to a set of three colors there are $x,t\in\C$ and
$\sigma\in\{-1,1\}$ with $|t|=1$, $c(x)=c(x+t)$ and
$c(x)=c(x+\sigma iHt)$. The proof uses only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

Lean combines two statements over $\R$ in \texttt{Graham.Full.realInputs}.
\begin{itemize}
\item[(A)] Above a common threshold $H_0\ge1$, every Borel three-coloring
has a positive measure of monochromatic placements with $\sigma=1$.
\item[(B)] For each $H>1$, if a three-coloring avoids both signs, there is a
Borel three-coloring whose monochromatic placements with $\sigma=1$
form a null set.
\end{itemize}
Together they give the theorem. The proof of (A) includes a proof of the case it
needs of the rearrangement inequality of Christ and Iliopoulou
(Appendix~\ref{sec:smooth}). The proof of (B) adapts OpenAI's Lean code for the
rigidity theorem \cite{OpenAI}, with the number field step replaced by
Lemma~\ref{lem:span}. Appendix~\ref{sec:lean} explains how Lean
encodes Borel colorings and null sets by open rectangles and cube covers,
and lists the local statements checked.

The following statements are proved in this paper but not in Lean in the
generality stated.
\begin{itemize}
\item Lemma~\ref{lem:transfer} as stated, for a coloring of $F[i]$ and with
null sets for both signs. Statement (B) is the part used for Theorem~\ref{thm:main}.
\item Lemma~\ref{lem:rigid} for every countable real closed subfield of $\R$. Lean proves
what (B) needs, for the field of Lemma~\ref{lem:transfer}.
\item Three remarks in Section~1: the converse in
\emph{Congruent copies}, the minus sign in \emph{The other orientation} and
the use of Lemma~\ref{lem:extract} in \emph{Finite witnesses}.
\end{itemize}
For Lemmas~\ref{lem:transfer} and~\ref{lem:rigid}, Appendices~C.6, C.7, D.2 and~E.1
name the Lean theorems that complete steps outlined there.

The Lean files and instructions for checking them are in the
\href{https://github.com/6/clank-lab/tree/long-right-triangles-v2/results/long-right-triangles}{online companion}.
The first version of this paper, under a different title, took the
inequality of Christ and Iliopoulou as an assumption in Lean. An OpenAI model
completed the Lean proof, and an Anthropic model independently checked the
statement and replayed the proof of Theorem~\ref{thm:main}.

\begin{appendices}
\section{Smoothing at unequal scales}\label{sec:smooth}
For Lemma~\ref{lem:smooth} we give an outline. The Lean proof applies
\texttt{Graham.\allowbreak TorusSmoothing.\allowbreak eq1\_\allowbreak torus\_\allowbreak smoothing}
to \texttt{Graham.Pollard.arc\_bound}.

A turn of order $r$ moves the far vertex by order $Hr$. At first order
the three displacements along their tangent lines have parameters
$u,v,v-u$. This additive relation permits a sharp rearrangement bound.

Let $G$ be a compact connected abelian group with Haar probability $\mu$.
For measurable $f,g,h:G\to[0,1]$, Christ and Iliopoulou \cite[Theorem~1.5]{CI} proved
\begin{equation*}\label{eq:ci}\tag{CI}
 \int_G (f*g)\,h\dd\mu\ \le\ \int_{\T}(\ind_A*\ind_B)\,\ind_C ,
\end{equation*}
where $A,B,C$ are the arcs of $\T=\R/\Z$ centered at zero with lengths
$\int f$, $\int g$ and $\int h$.

The Lean theorem \texttt{Graham.\allowbreak Pollard.\allowbreak arc\_bound}
is~\eqref{eq:ci} for Borel functions on a second-countable compact
connected Hausdorff abelian group.
Christ and Iliopoulou \cite[Sections~2 and~3]{CI} deduce the inequality
for sets from an inequality of Tao \cite[Theorem~1.1]{Tao}, the compact connected abelian
analogue of Pollard's inequality for cyclic groups of prime order
\cite{Pollard}. In the main case we truncate the convolution at the level they use, but work
directly with functions. Our Lean proof of the truncated convolution bound adapts
Tao's proof \cite[Section~2]{Tao}, which uses an argument of Ruzsa \cite{Ruzsa},
with pointwise minima and maxima in place of intersections and unions.

\subsection{A convex count}
For independent uniform $x,y\in\T$ let $\Gamma(a,b,c)$ be the probability that
$x$, $y$ and $x+y$ lie in the arcs of lengths $a,b,c$ centered at $1/2$.
This function is continuous and separately convex, and it has the same
zero set as $\Phi$. Applying~\eqref{eq:ci} with $1-B$ in place of $B$
shows that on a compact connected abelian group the integral of
$A(x)B(x+z)C(z)$, for measurable $A,B,C$ with values in $[0,1]$, is at
least $\Gamma(\int A,\int B,\int C)$.

Take $I=(-1/10,1/10)$ and uniform probability $\nu$ on the pairs
$(u,v)$ with $u,v,s\in I$, where $s=v-u$. If measurable $a_n,b_n,c_n:I\to[0,1]$
converge weakly to constants $a,b,c$, then
\begin{equation}\label{eq:compact}
 \liminf_n\int \Gamma(a_n(u),b_n(v),c_n(s))\dd\nu\ \ge \Gamma(a,b,c).
\end{equation}
To see this, form sets in $\T^2$ whose vertical sections over $I$ are arcs of
lengths $a_n,b_n,c_n$. Along a subsequence their Fourier coefficients
converge to those of functions on a compact connected group that maps
onto the horizontal circle with connected kernel. Over $I$ the fiber means
are $a,b,c$, so the rearrangement bound on the kernel gives the claim.
Averaging $\Gamma((1-\ep)a+\ep x,(1-\ep)b+\ep y,(1-\ep)c+\ep z)$ over a smooth
density in $(x,y,z)\in(0,1)^3$ gives a smooth separately convex $\Psi$, close to $\Gamma$ for
small $\ep$, that still satisfies~\eqref{eq:compact}.

\subsection{A relative error estimate}
Write $d_i=A_i-a_i$ for functions $A_i:I\to[0,1]$ and constants
$a_i\in[0,1]$, evaluated at $u,v,s$ respectively. Put $V=\sum_i\int_I d_i^2$.
For each $\lambda>0$ some finite list of interval indicators $\varphi$
and constant $C_\lambda$ give
\begin{equation}\label{eq:relative}
 \int [\Psi(a+d)-\Psi(a)-\nabla\Psi(a)\cdot d]\dd\nu
 \ge -\lambda V-C_\lambda\sum_{i,\varphi}\left(\int_I\varphi d_i\right)^2 .
\end{equation}
For $V$ bounded below this follows from~\eqref{eq:compact} by compactness.
For small $V$ the remainders in one variable are nonnegative by convexity,
so only the mixed terms matter. These are $\Psi_{ij}(a)d_id_j$ up to $O(V^{3/2})$,
and approximating the pair densities by combinations of rectangles bounds their
integrals by a small multiple of $V$ and the interval tests.

\subsection{Summing over scales}
Write $r_0$ for the radius $r$ of Lemma~\ref{lem:smooth}. Replace disk
averages by Gaussian ones. By the energy hypothesis this
costs $o(1)$ at the radius $r_0$. Put $\kappa=H^{1/20}$ and
$r_j=r_0\kappa^{-j-\theta}$ for $j\ge1$. Let $U_j$ be the energy of the
three functions near the scale $r_j$, with decaying weights on either
side, and $E_j$ the energy at frequencies between about
$1/(H^2r_j)$ and $1/r_{j+1}$, where a frequency $\xi$ of $f_i$ counts as $D_i|\xi|$. Averaging over
$\theta\in[0,1]$ gives a choice with $\sum U_j=o(1)$ and $\sum E_j=O(1)$.

To pass from $r=r_j$ to $r_{j+1}$, move the triangle by
\[
 t'=\rot_{rs}t,\qquad x'=x+ruJ\rot_{rs/2}t ,
\]
where $J$ is a quarter turn and $s=v-u$. This preserves the law of $(x,t)$. To first
order the vertices move along their tangent lines by $ru$, $rv$ and
$rsH$. Apply~\eqref{eq:relative} to the finer averages along these lines.
The variance is $O(E_j)$, with a constant independent of $\lambda$, and
the interval tests cost $O(U_j)$. The linear term costs
$O(U_j+\sqrt{U_jE_j}+E_j/H)$, since the motion is inverted by negating $(u,v)$. Writing $a(r)$ for the
averages at the three vertices, we get
\[
 \E\Psi(a(r_{j+1}))-\E\Psi(a(r_j))
 \ge -C\lambda E_j-C_\lambda(U_j+\sqrt{U_j E_j})-o(1)E_j .
\]
Sum over all $j$ at fixed $H$. Then let $H\to\infty$, $\lambda\to0$ and
$\Psi\to\Gamma$, in this order.
In the limit the count of the averages is at most the original count.
As $\Gamma$ and $\Phi$ have the same zeros, vanishing in mean is the
same for both, and Lemma~\ref{lem:smooth} follows.

\section{Locating the first small presence}\label{sec:scales}
We outline the construction of the tree in Section~2.1. The complete
proof of Lemma~\ref{lem:meas} for Borel colorings is the Lean theorem
\texttt{Graham.Full.inputs\_measurable}. It follows one path of the tree.
Suppose Lemma~\ref{lem:meas} fails along $H\to\infty$ and take Borel
representatives. Put $R=H^{1/10}$, the radius of the disks defining presence, and $q_s^c=P_R l(p_s^c)$, with
$l,g,e$ as in Section~2.1.

\subsection{Choosing radii}
A radius is a \emph{gap} for a function if it satisfies the energy
hypothesis of Lemma~\ref{lem:smooth}, with the factor $D_j$ included.
Given countably many bounded sequences of inputs and an open interval of
exponents, we can pass to a subsequence and choose an exponent $\beta$ in
the interval for which all the radii we need, of the form $sH^{\beta+j}$, are gaps. Indeed the
limiting distributions of energy on the scale $\log_H|\xi|$ have only
countably many atoms. Truncating to disks of radius $O(H)$ and
periodizing carries Lemma~\ref{lem:smooth} over to the plane.

\subsection{A starting interval}
For each $\eta>0$, all small $\delta$ and then all large $H$, we claim that at every
$H^{-5}\le s\le H^{-1}$ the set $\{\min_c q_s^c\le2/5\}$ occupies less
than a fraction $\eta$ of every $H$-disk.

Take gaps $r_i=H^{1-\alpha-i}$, $0\le i\le7$, with $\alpha\in(1/3,1/2)$.
At $r_0$ every color is present almost everywhere in the limit. Indeed smoothing and
a Plancherel estimate show that a color of density at least $1/2$ at $x$
has density zero at $x+Zt$. If a color were missing at one vertex of a
spindle of side $H$, this would pass along the edges, and choosing a color
of largest density at each vertex would be a proper three-coloring.
The spindle has none. In each of its two rhombi such a coloring gives $v_0$ and the
opposite vertex the same color, so $v_0,v_3,v_6$ would agree,
which is impossible on the edge $v_3v_6$.

Unit spindles now carry a bound from $r_{i-1}$ to $r_i$. If all
presences at $r_{i-1}$ are at least $3/7$, two positive weights on an
edge sum to at most $4/7$. The spindle bound with $\tau=4/7$ shows
that each color has density at least $1/2$ on a proportion at most $2/7$.
As some color always has density at least $1/2$ where another is missing, all
presences at $r_i$ are at least $1-4/7=3/7$. Since $r_7$ is much
smaller than $H^{-5}$, concavity of $z\mapsto\min(1,z/\delta)$ carries
the bound $3/7>2/5$ to every $s$ in the range.

\subsection{The first failure and the tree}
Among the radii $H^{-1}2^{-k}$ let $s$ be the first at which the bad set
$\{\min_c q_s^c\le2/5\}$ occupies at least a fraction $\eta$ of some
$H$-disk. It exists because the presences sum to one in the limit of
small radii, and $s<H^{-5}$ by B.2. Choose gaps $d_j=H^{j-\beta}s$ for
$0\le j\le3$ and $a=H^{-\gamma}$, with $\beta\in(1/4,1/2)$ and
$\gamma\in(1/3,1/2)$. Put $\Delta_0=R$, $\Delta_1=\Delta_2=\Delta_3=Ha$ and
\[
 Q_j^c=P_{\Delta_j}l(p_{d_j}^c),\qquad M_j^c=P_{\Delta_j}g(p_{d_j}^c).
\]
Take the root uniformly in a part of the bad set of area comparable to $\eta H^2$. At a node $X$
of depth $j<3$ take a uniform rotation $U$ and a uniform offset $y$ in the
disk of radius $\Delta_j$, and put $V_i=X+y+Uv_i$. Orient each edge $ik$ of the
spindle once and place its child at $V_i+ZU(v_k-v_i)$. Record
$(m_i,h_i,n_i)=P_a(l,g,e)(p_{d_j}^c)(V_i)$ for each color. The tree is
a weak limit of these samples as $H\to\infty$ and then $\eta\to0$, with
$\delta$ chosen for each $\eta$.

The five properties hold for the following reasons.
Two applications of Lemma~\ref{lem:smooth}, first to the color
indicators and then to their images under the ramps, give (iv).
Averaging over $y$ gives (iii). The displacement to
a child is spread over a circle of radius comparable to $H$, and the bad
sets at the coarser scales have density $O(\eta)$. By the decay of the
circle multiplier the mean deficit of a presence below $2/5$ at a node other
than the root is $O(\eta^{1/5})$. This gives the lower bounds in (i), and
the bound at the root follows by concavity as in B.2.
For (v), $l$ of one component of a probability vector and $g$ of the
other two sum to one before clipping, and so to at least one after it. The bound on
$h_i-n_i$ is Lemma~\ref{lem:clip}, averaged.

\paragraph{From node means to stages.}
For Lemma~\ref{lem:stages} fix the deficient root color on a third of the
root set and follow the child on $v_0v_1$ at each depth. The means of
$Q^c,M^c$ over the law at one depth give the triples $Q,M$ of
Appendix~F, and $N$ is the triple $Q$ at the next depth. A continuous
observable with mean $b$ is, on the support of its law, either constant or
takes values strictly on both sides of $b$. This gives the balance conditions.

\section{Rotation-invariant spectra}\label{sec:rigid}
Here we prove Lemma~\ref{lem:rigid}. The argument in C.1--C.5 and C.7 is
OpenAI's \cite{OpenAI}, who treated the algebraic numbers. Plasma AI
\cite{Plasma} showed that it applies to every countable algebraically
closed subfield of $\C$ that is stable under conjugation and has the
finite spanning property of C.6, and proved that property for the
algebraic closure of $\Q(x)$, $x$ real. We prove it for every subfield
containing $i$. The notation in this appendix is local to it, apart from
$E$, $F$ and $\mathcal U$.

Let $D$ be the compact metrizable dual of discrete $E$, written additively.
Put $\psi_z(d)=d(z)$, $(ud)(z)=d(uz)$ and $U_u f(d)=f(ud)$ for $u\in \mathcal U$.
We measure phases in turns, so phase $s$ represents $e^{2\pi i s}$.
The subgroup $C$ of ordinary continuous characters
is Borel, since they extend uniquely to the completion and the frequency
plane is a countable union of compact sets. Call a $\mathcal U$-invariant
probability giving $C$ mass zero \emph{wild}. By ergodic decomposition
for countable groups we may take our wild probability $\mu$ ergodic.
Write $X=(D,\mu)$. The countable abelian group $\mathcal U$ is divisible since
$E$ is algebraically closed and roots of unit vectors have modulus one.

\subsection{A line test}
We show that averaging a wild measure's Fourier coefficients along
a line gives zero in the sense of~\eqref{eq:line}. This will exclude
a positive lower bound on an interval in C.7.
For any wild $\nu$ and any probability $\lambda\ll\nu$, almost every
$d$ restricts discontinuously to $F$. Indeed on infinitely many
pairwise nonparallel lines with directions in $\mathcal U$ the Borel continuity
events have equal $\nu$-mass and intersect pairwise only in $C$,
by change of basis.

On bounded functions of bounded support on $F$ take the positive
translation-invariant integral $I$ obtained by summing over integer
translates and applying an invariant mean on $F/\Z$ (amenability).
For continuous compactly supported functions on $\R$ it gives the usual
integral by density of $F/\Z$ and uniqueness of Haar probability
on the circle. For such $\phi$ and nonzero integers $n$,
\begin{equation}\label{eq:line}
 I_t\left(\phi(t)\int\psi_{nt}\dd\lambda\right)=0.
\end{equation}
Indeed multiplication by $\psi_{nt}$ on $L^2(\lambda)$ defines a
representation $T_t$ with no nonzero vector $v$ having continuous orbit
in the ordinary topology. Its diagonal coefficient would be uniformly
continuous, extending to a continuous positive definite function on
$\R$. By Bochner's theorem there and Fourier uniqueness on the dual
of discrete $F$, the image of $|v|^2\lambda$ under
$d\mapsto(t\mapsto d(nt))$ would be supported on ordinary continuous
characters. This is impossible, because almost every $d$ restricts
discontinuously to $F$. The weak integral $I_t\phi(t)T_t1$
exists by Riesz representation. Its norm change under $T_s$ is bounded
by the ordinary $L^1$ translation difference of $\phi$, so it vanishes.
Taking the inner product with $1$ gives~\eqref{eq:line}. Thus for nonnegative $\phi$ of
integral one and continuous circle tests $B$, trigonometric approximation
gives
\[
 I_t\left(\phi(t)\int B(\psi_t)\dd\lambda\right)=\int B\dd\mathrm{Haar}.
\]
This avoids interchanging an invariant mean with an ordinary integral.

\subsection{A closure criterion}
Work modulo null sets. A factor of $X$ is a sub-$\sigma$-algebra, and a
$Y$-function is one measurable for the factor $Y$. Conditional laws $\mu_w$ given a factor $W$
exist on these standard spaces, since even a join along a chain is
countably generated modulo null sets by separability of the measure
algebra. Write $\nu_W$ for the law of $d-d'$ for two independent draws
given $W$. We call an invariant factor $W$ \emph{admissible} if
$\nu_W(C)=0$, so that $\nu_W$ is wild. The trivial factor is admissible,
since any coset of positive mass has finite $\mathcal U$-orbit, hence is fixed
by divisibility. Then $(u-1)d\in C$ for a representative and $u\ne1$,
forcing $d\in C$ since multiplication by $u-1$ on $E$ is a homeomorphism.
For any finite measurable partition $\mathcal P$,
$\nu_{W\vee\mathcal P}\ll\nu_W$ by restricting both draws to the same
cell of positive conditional mass. Hence~\eqref{eq:line} also holds for
$\lambda=\nu_{W\vee\mathcal P}$.

Suppose an invariant $Y$ has the following property. For each finite
list of bounded $Y$-functions and each $\ep>0$, some admissible
$W\subseteq Y$ and finite $Y$-partition $\mathcal P$ allow approximation
of all rotations of each function to $L^1$ error $\ep$ on
$Z'=W\vee\mathcal P$. We claim $Y$ is admissible.

Suppose $Y$ is not admissible. The function $d\mapsto\mu_{Y(d)}(d+C)$
is measurable by the Borel difference relation and invariant under
rotations. Its integral is $\nu_Y(C)>0$, so by ergodicity it is almost
surely a positive constant. Thus for almost every conditional law, the
coset containing a sample has the same fixed mass almost surely. Such a
law is carried on $m$ cosets of mass $1/m$ each, with $m$ fixed.

Divide the circle into $M=10000m^2$ equal half-open bins. The histogram
of $\psi_\delta$ given $Y$ records the conditional probability of each
bin. For sufficiently small positive $\delta\in F$ the largest $3m$
entries have expected total at least $.99$. Indeed, for two independent
draws given $Y$, the probability that they lie in the same coset but
their phases at $\delta$ differ by more than $1/M$ tends to zero by
dominated convergence. In each coset sample a center from its normalized
restriction and keep its bin and both neighbors. The expected mass
missed is at most $m$ times that probability. Keeping the $3m$ most
probable bins does at least as well, without a measurable choice of
centers.

Apply the approximation property to these $M$ bin probabilities with
$\ep=.005/M$. Rotating each function by $u$ gives the corresponding
bin probability for $\psi_{\delta u}$ given $Y$. Passing from $Y$ to
$Z'$ changes the histogram by at most $2M\ep$ in expected sum of absolute
errors, since $\|f-\E(f\mid Z')\|_1\le2\|f-g\|_1$ for each $Z'$-measurable
approximant $g$. The top $3m$ bins therefore capture at least $.98$ in
expectation for every $u$.

For $t\in F$ with $|t|\le2\delta$, write $t=\delta(u+v)$ with $u,v\in \mathcal U$
by the chord formula. Keep the top $3m$ bins for each of $\psi_{\delta u}$
and $\psi_{\delta v}$ given $Z'$. The resulting $9m^2$ bin pairs capture
at least $.96$ in expectation by the union bound. By Cauchy--Schwarz,
two independent draws given $Z'$ land in the same kept pair with
probability at least $.96^2/(9m^2)$ after averaging. On this event
their difference has $\psi_t$ within $2/M$ turns of $1$. This contradicts
the line test for $\nu_{Z'}$ with $\phi$ supported in this interval of
$t$ and a continuous majorant of that arc of integral at most $6/M$.

\subsection{A maximal factor}
We choose a maximal factor preserving this property and prove
ergodicity of its relative product, which we need for the averages
in C.4.
A chain of admissible factors has admissible join by this criterion.
Indeed a finite list can be approximated on a single earlier factor by density
of the union, and rotations preserve the errors. Take a maximal admissible $W$
by Zorn's lemma. The diagonal action on $R=X\times_W X$, the law of
two draws given $W$, is ergodic.

Otherwise take a nonzero real-valued bounded invariant kernel $\Theta$
of mean zero on $R$, for instance the centered indicator of an invariant
set of intermediate measure. Both conditional row and column means
vanish by ergodicity on $X$. For bounded $g$ put
\[
 J_g(d)=\int\Theta(d,d')g(d')\dd\mu_{W(d)}(d').
\]
If every $J_g$ were zero, $\Theta$ would be orthogonal to every product
of bounded functions of $d$ and $d'$, contradicting density in $L^2(R)$.
Each $J_g$ has conditional mean zero given $W$, so adjoining these
functions to $W$ generates a strictly larger factor $Y$. It is invariant
since $U_uJ_g=J_{U_ug}$.

Approximate $\Theta$ in $L^2(R)$ to error $e$ by a finite sum
$\sum_i a_i(d)b_i(d')$ of bounded products. For every $u$, this
approximates $U_uJ_g$ in $L^2$ to error $e\|g\|_\infty$ by
$\sum_i a_i\E(b_i U_u g\mid W)$. Projecting onto $Y$ replaces the $a_i$
by their conditional expectations given $Y$ without increasing the
error. Approximate these expectations by functions constant on one
finite $Y$-partition. The coefficients are uniformly bounded in $u$,
so the same partition works for all rotations.

This proves the approximation property for the generators. Clipping
the approximations to the generator bounds before multiplying gives
it for their algebra. Since $\Theta$ is real,
$\overline{J_g}=J_{\bar g}$, so this algebra is closed under conjugation.
By density and common refinement the property holds for every finite
list of bounded $Y$-functions. The criterion in C.2 now makes $Y$
admissible, contradicting maximality of $W$.

\subsection{Three rotations}
We show that in the three-rotation average used in C.5 we can
replace each function by its projection onto the maximal factor.
Take averages over any F{\o}lner sequence in $\mathcal U$. Write $P$ for
conditional expectation onto $W$ on either $X$ or $R$. For bounded
$f,h$ on $X$ and nonzero integer $a$,
\begin{equation}\label{eq:mix}
 \av_u\|P(fU_{u^a}h)-Pf\,U_{u^a}Ph\|_2^2\longrightarrow0 .
\end{equation}
Subtract $Pf$ from $f$ and $Ph$ from $h$. For the resulting centered
functions the squared norm is the integral on $R$ of
$(f\otimes\bar f)U_{u^a}(h\otimes\bar h)$. The power map is surjective,
so the action through $u^a$ is ergodic on $R$. The mean ergodic theorem
gives the product of the two integrals, which vanish by centering.

Equation~\eqref{eq:mix} also holds for functions on $R$. For simple
tensors, conditional independence over $W$ writes each conditional
expectation as a product. Subtracting the products gives two errors
of the preceding type with bounded multipliers. Extend by linearity
and $L^2$ approximation in one argument at a time. Each error is at
most twice the other function's sup norm times the approximation error.
In particular, for a bounded function $J$ on $R$ with $PJ=0$,
\[
 \av_u|\langle J,U_{u^a}J\rangle|^2\longrightarrow0 .
\]

Consider the average of the integral on $R$ of three bounded functions
rotated by $1,u,u^2$. Expand each function as its projection plus a
centered function. In any term containing a centered function $J$, apply
the inverse rotation of one of the other functions to all three. This
leaves the integral unchanged and fixes that other function. It suffices
to show that the average of
$V_u=(U_{u^a}J)(U_{u^b}G)$ tends to zero in $L^2(R)$, where $G$ is the
third function and $a,b$ are distinct nonzero integers.

For fixed $k$, the average of $\langle V_u,V_{ku}\rangle$ tends to
$\langle J,U_{k^a}J\rangle\langle G,U_{k^b}G\rangle$. Indeed, applying
$U_{u^{-a}}$ leaves only a rotation by $u^{b-a}$, so the mean ergodic
theorem applies. Replace $V_u$ by its average over translates $V_{ku}$
for $k$ in a fixed F{\o}lner set. The F{\o}lner property makes the
change in the mean tend to zero. Jensen's inequality bounds the limsup
of the squared norm by the average of the limiting correlations at
lags $k^{-1}k'$ over pairs in that set.

As the set grows, the double average of squared correlations of $J$
tends to zero. Indeed it is the squared norm of the ergodic average of
$J\otimes\bar J$ on $R\times R$ for the action through $k^a$. The squared
norm of its invariant projection is the limit of the single average of
squared correlations, already shown to be zero. Cauchy--Schwarz and
boundedness of the correlations of $G$ now give the claim. Thus we may
replace all three functions by their projections in the limiting average.

\subsection{Radial inequalities}
Put $F_z(d,d')=\psi_z(d-d')$ and $m(z)=\int F_z\dd R=\|P\psi_z\|_2^2$.
This is radial, and $PF_z=|P\psi_z|^2\in[0,1]$. For positive $A,B\in F$
and $\rho=\sqrt{AB}$,
\[
 |A-Bu^2|=|-\rho+(A-B)u+\rho u^2|\qquad(u\in \mathcal U)
\]
as one sees by dividing by $u$ and squaring the moduli. Since $m$ is
radial, we may equate the averages of $m$ at the two arguments.
On the left, $m(A-Bu^2)=\int F_A U_{u^2}F_{-B}\dd R$. The squaring map
is onto, so the action through $u^2$ is ergodic on $R$ and the average
tends to $m(A)m(B)$. On the right we integrate
$F_{-\rho}U_u F_{A-B}U_{u^2}F_\rho$. By C.4 we may project all three
functions onto $W$ in the limit. Bounding the two outer projections
by one leaves an integral of $U_u PF_{A-B}$, equal to $m(|A-B|)$. Hence
\[
 m(|A-B|)\ge m(A)m(B),\qquad
 \av_u m(2r|\operatorname{Re}u|)\longrightarrow m(r)^2 .
\]
The first inequality also holds when $A=0$ or $B=0$, since $m(0)=1$.
For the second formula, take $r>0$ in $F$ and use
$|r+ru^{-2}|=2r|\operatorname{Re}u|$. The same ergodic argument applied
to the integral of $F_r U_{u^{-2}}F_r$ gives the limit.

Put $\ell=-\log m$, with $\ell=+\infty$ where $m=0$. The first inequality
says that $\ell(|A-B|)\le \ell(A)+\ell(B)$. If $m(r)>0$ for some positive $r$,
choose finite $T$
with $e^{-T}<m(r)^2$. The set of $u$ with $\ell(2r|\operatorname{Re}u|)\le T$
has finitely many translates covering $\mathcal U$, since otherwise we could
translate each finite F{\o}lner set into its complement. Fix
$q_1,\ldots,q_J$ so that for every $v$ some $q_jv$ belongs to this set.

\subsection{Finite spanning}
We need the following for the list $q_1,\ldots,q_J$ of C.5. There is a finite
set of tests $s\in \mathcal U$ such that for \emph{every} assignment
$s\mapsto j(s)$ the rational span of the $q_{j(s)}s$ contains $1$ and $i$.
This is Lemma~\ref{lem:span}, proved in Lean as
\texttt{Graham.\allowbreak Axes.\allowbreak spanning}. For the algebraic closure of $\Q(x)$ it
is due to Plasma AI \cite{Plasma}. The proof of Proposition~6.5 there
also uses test units that are rational functions of one fixed unit and
splits products of two of them by partial fractions. Here we use interpolation and a grid cover to finish
the argument.

Multiplying tests by rational-coordinate unit vectors reduces the claim to
finding $1$ in the span over $k=\Q(i)$. For $q\ne1$ write
$q=(T+i)/(T-i)$ with $T\in F$, and set $w_a=(T-\bar a)/(T-a)\in \mathcal U$ for
$a=m+im^2$, $m\ge2$ an integer. By partial fractions, on four or more
parameters the products $w_aw_b$ with $a\ne b$ already span $1$ and every
single $w_a$ over $k$. The tests are products of powers of the $q_i$ with
one such pair for each $i$. After a selection the index $j(s)$ depends only on
the powers. Interpolation then shows that the exponents for which
the span contains the corresponding power times all these factors form an
interval on every coordinate line. Lemma~\ref{lem:grid} gives the exponent
zero, so $1$ is in the span.

\subsection{Forcing an interval}
The cost $\ell$ satisfies $\ell(0)=0$ and $\ell(A-B)\le \ell(A)+\ell(B)$ for $A\ge B\ge0$
in $F$. By C.5, for every $v\in \mathcal U$ some $j$ has
$\ell(2r|\operatorname{Re}(q_jv)|)\le T$. From these facts and finite
spanning, the Lean theorem \texttt{Graham.\allowbreak Axes.\allowbreak forcing\_\allowbreak interval} gives
$\ep>0$ and an integer $M$ with $\ell\le4MT$ on $F\cap[0,\ep)$.
Its idea is to write a positive integer $n_0$ as an integer combination of the
$q_{j(s)}s$, with coefficients bounded over all assignments. Then each small
$z=2rn_0\operatorname{Re}v$ is a signed sum of boundedly many numbers
of cost at most $T$. Reducing the partial sums modulo the largest of these
numbers keeps them nonnegative and costs at most $4T$ a step.

Thus the Fourier coefficients $m$ of $\nu_W$ are bounded below by a
positive constant on an interval about zero,
contradicting~\eqref{eq:line} with $n=1$. Consequently $P\psi_r=0$
for every positive $r\in F$. Rotation invariance and Fourier uniqueness
give Haar measure, proving Lemma~\ref{lem:rigid}.

\section{Conditional pairs and parity}\label{sec:pair}
Fix $H>1$ and use the countable field of Lemma~\ref{lem:transfer}.
In $\{1,2,3\}^E$ the avoiding labelings form a nonempty closed subspace
stable under direct motions over $F$. Average a point mass along a left
F{\o}lner sequence and take a weak limit. The group is amenable as an
extension of an abelian group by an abelian group. The resulting law
is invariant and avoids all the specified triples almost surely.

For the indicator $I_x$ of any one color we have
\[
 \E I_x I_y=B(x-y)+a\ind_{x=y},\qquad a\ge0,
\]
with $B$ continuous in the ordinary topology. Indeed the correlation
is positive definite by the Gram property. Its Bochner measure on the
dual of discrete $E$ is $\mathcal U$-invariant by uniqueness. Restriction to
ordinary continuous characters gives $B$ by dominated convergence.
The complementary measure, if nonzero, normalizes to Haar by
Lemma~\ref{lem:rigid}. It contributes only on the diagonal.

\subsection{Local probabilities}
Following \cite{OpenAI,Cr}, average $I$ at any $n$ distinct offsets from
$x$ of lengths at most $1/n$ in $E$. This converges in $L^2$ to $P_x$
independent of the lists. Inner products of averages at $x$ tend to
$B(0)$, since lists of sizes $n,m$ give diagonal contribution at most
$a/\max(n,m)$. Likewise $\E I_x P_y=\E P_x P_y=B(x-y)$.
Thus $P_x$ is continuous in $x$ in $L^2$ and equivariant under direct
motions, and $W_x=I_x-P_x$ is orthogonal to $W_y$ for $x\ne y$.
The three $P$'s are nonnegative and sum to one almost surely.

Let $\mathcal F$ be generated by all these variables. For $x\ne y$,
any bounded function $h$ of the label at $x$ and any bounded continuous
function $f$ of finitely many $P$'s, $\E W_y h f=0$. Rotate about $x$
by distinct rational-coordinate rotations tending to identity. The
rotates of $f$ converge in $L^2$ to $f$, while those of $W_y$ are
orthogonal with bounded norms and so tend weakly to zero. Extend by
density to bounded $\mathcal F$-measurable $f$. Taking $h$ constant
first identifies $P_y$ as the conditional probability of its color.
General $h$ gives conditional independence of every distinct pair.

Take the regular conditional law of the label array given the probability
array, using measurable versions of the limits. Both countable products
are standard Borel. All pair identities and all avoidance constraints
hold for this one law off a common null set by countability.

\subsection{A constraint in characteristic two}
For one color write $p(x)=P_x$. For $Z=\pm iH$ we claim
\begin{equation}\label{eq:half}
 \Pr(p(0)=p(1)=p(Z)=1/2)=0 .
\end{equation}
By countability and invariance this suffices for all placements in $E$.
The complete proof is the Lean theorem
\texttt{Graham.\allowbreak Transfer.\allowbreak Parity.\allowbreak half\_\allowbreak excluded\_\allowbreak ae}, for both signs. We
outline it.

Suppose the event in~\eqref{eq:half} has positive probability. Given the
local probabilities on this event, the three color indicators are
uniform in pairs and are never all one. Each outcome with exactly two
ones therefore has probability $1/4$, and $000$ has the remaining
quarter. The indicators sum to zero in $\mathbb F_2$ almost surely.

Since the $p(x)$ have a common law and are continuous in mean square,
the indicators of the events $p(x)=1/2$ are also continuous in mean
square, by the approximation argument in the proof of
Lemma~\ref{lem:transfer}. For any fixed finite number of sufficiently
nearby triangles, the half-probability events thus hold simultaneously
with positive probability, by the union bound. On this intersection
all the parity equations hold almost surely.

Let $G$ be the additive group of sequences in $E$ tending to zero,
modulo eventual equality. Let $U$ consist of the corresponding classes
of sequences in $\mathcal U$ tending to $1$, under multiplication. For every
nonzero $d\in G$ there are functions $f,g,k:G\to\mathbb F_2$ with
$f(0)\ne f(d)$ and
\begin{equation}\label{eq:parity}
 f(x)+g(x+t-1)+k(x+Z(t-1))=0\qquad(x\in G,\ t\in U).
\end{equation}
Indeed, for finitely many equations take a sufficiently late index
where the representative of $d$ is nonzero and all required equalities
of representatives hold. Include the triangles based at $0$ and at
that representative with direction $1$. Given the local probabilities
on the intersection above, the indicators at these two base points
differ with probability $1/2$ by pair independence. Reading the
indicators near $0,1,Z$ gives a solution of the finite system.
Compactness gives a simultaneous solution.

To see why this is impossible, let $T_h$ denote translation by $h$ in
the group ring $\mathbb F_2[G]$. Let $\mathcal I$ be the ideal generated
by the $3\times3$ determinants with rows $(1,T_{t-1},T_{Z(t-1)})$,
$t\in U$. By~\eqref{eq:parity} each such matrix kills the column
$(f,g,k)$, so multiplication by the adjugate shows that every element
of $\mathcal I$ kills $f$. Modulo any prime ideal containing $\mathcal I$,
translations give a
character $\chi$ of $G$ for which the points
$(\chi(t-1),\chi(Z(t-1)))$ are collinear. If $\chi$ is nontrivial, an
affine change turns the first coordinate into $z_t$ and the second into
$1+z_t$. Doubling a chord $t-s$ about its midpoint direction squares the ratios
$z_t/z_s$ and $(1+z_t)/(1+z_s)$, hence squares $z_t$ and $z_s$ themselves
when they differ.
Lemma~\ref{lem:fourth} and reflections of $U$ then give $z_t^4=z_t$
for all $t$. So $\chi^3=1$, and $\chi$ is trivial since $G$ is divisible.
Hence $T_d-1$ lies in every prime containing $\mathcal I$, and
$T_{2^md}-1=(T_d-1)^{2^m}\in\mathcal I$ for some $m$. Thus $f(0)=f(2^md)$
for every solution of~\eqref{eq:parity}, contradicting the existence
statement for $2^md\ne0$.

\section{Rounding and extension}\label{sec:round}
\subsection{The rounding rule on a rectangle}
Fix the probability array outside the common exceptional set. The ordered
rule is the one in the proof of Lemma~\ref{lem:transfer}. In the order
$x,x+t,x+iHt,x+t+iHt$ the signs at the four possible right angles
are $+,-,-,+$, so avoidance and~\eqref{eq:half} apply to all four triples.
By (a), (b) and (d) of Section~2.2 the labels satisfy the hypotheses of
Lemma~\ref{lem:round} after discarding a null event. Hence no three corners get the same rounded
color. Lean proves that lemma as \texttt{Graham.round\_probability}.
The idea is as follows.

Call a corner full if all three of its probabilities are positive. By the
proof of Lemma~\ref{lem:transfer} its color always repeats, and the other
three vectors sum to $(1,1,1)$. If exactly two corners are full,
Lemma~\ref{lem:weights} shows that both have probabilities
$2/5,2/5,1/5$ in some order. Two full corners cannot share an edge.
In the nonuniform case the two rectangles on that edge would give two sites
that both have a certain color with probability at least $12/25$, while independence gives
$(3/5)^2=9/25$. In the
uniform case Lemma~\ref{lem:ladder} gives a contradiction. So at most
two corners are full, and two full corners are diagonal.

A corner that is not full has some probability at least $1/2$. Three
corners with probability at least $1/2$ of the same color would all have
exactly $1/2$, contrary to~\eqref{eq:half}. Two full corners both
round to their color of probability $1/5$, and the other two corners do not.
In the remaining case one full corner has all probabilities below $1/2$
and two others round to the same color $i$. One finds that all
probabilities at the full corner are at least $1/4$ and that $i$ comes
first in the fixed order. The last rule then chooses the second color.

\subsection{A Borel version}
We extend the rounded colors to obtain a Borel coloring with null
monochromatic placement sets. We follow the extension of selected
colors in Cr-Chromium-24 \cite[Section~4]{Cr} and the transfer
argument of OpenAI \cite{OpenAI}.
Before fixing the array, the rounded indicator vectors are continuous
in $L^2$ by the approximation in Lemma~\ref{lem:transfer}. Since their law is translation
invariant, the continuity is uniform, so the rounded colors extend by
completion to every point of $\C$. At each fixed point the extension is still a single label
almost surely. Approximate any real placement by placements in $E$,
using density of $\mathcal U$. Its probability of being monochromatic is zero
by the union bound.

For joint measurability take labels at nearest dyadic grid points with
fixed tie breaking, choosing meshes so disagreement probabilities with
the extension are uniformly at most $2^{-n}$ at step $n$. Use the
eventual label where it exists and a fixed default elsewhere. This
agrees almost surely at each fixed point with the extension and has
Borel spatial sections. Integrating over directions and successively
larger disks in the plane, for both signs, shows that almost every
realization has null monochromatic placement sets. This completes
Lemma~\ref{lem:transfer}.

\section{Statements checked in Lean}\label{sec:lean}

\subsection{The deduction from (A) and (B)}
This is the Lean form of statements (A) and (B) from Section~3
and of the deduction of Theorem~\ref{thm:main} from them.
\texttt{Claim} replaces the distances by their squares $1,H^2,1+H^2$ on $R^2$. It asks for a threshold at least
one above which every map $R^2\to\texttt{Fin}\ 3$ has a monochromatic
triple with these squared distances. \texttt{Inputs} consists of (A) and (B)
with the following conventions. Each color class of a regular coloring must
belong to the family generated by open rectangles under complement
and countable union. For the plus sign take the set of $(x_1,x_2,s)$
admitting a monochromatic placement with $t=(u,v)$, $u\ne-1$,
$v=s(1+u)$. Null means that for every $\varepsilon>0$ a sequence
of open cubes covers this set with every partial sum of cubed side
lengths at most $\varepsilon$. Positive in (A) means failure of
this nullity condition. Avoidance in (B) still tests all unit vectors.

\begin{lemma}[Conditional reduction]\label{lem:reduction}
Let $R$ be a linearly ordered commutative ring. Assume
$\texttt{Graham.Inputs}\ R$ as defined above. Then
$\texttt{Graham.Claim}\ R$ holds.
\end{lemma}

\begin{proof}
If the three squared distances never occur in one color, both signs
are avoided, since for $u^2+v^2=1$ and $k=\pm h$ the offsets
$(u,v),(-kv,ku)$ have squared lengths $1,h^2$ and squared separation
$1+h^2$. The second input produces a regular coloring
whose monochromatic plus placements form a null set, contradicting
the first above its threshold.
\end{proof}

Over $\R$ these conventions are the usual ones, as the module
\texttt{MeasureBridge} verifies. Open rectangles generate the Borel sets,
and covers by cubes of small total volume define Lebesgue nullity.
The parameter $s=v/(1+u)$ misses only the direction $(-1,0)$. In it the
angular probability has density $1/(\pi(1+s^2))$, so nullity is preserved
in both directions.

\begin{lemma}[Conditional Euclidean conclusion]\label{lem:euclidean}
Assume $\texttt{Graham.Inputs}\ \R$.
There is an $H_0\ge 1$ such that for each real $H>H_0$ the lengths
$1,H,\sqrt{1+H^2}$ satisfy the strict triangle inequalities and every
three-coloring of the Euclidean plane has a monochromatic triple
with these distances.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:reduction} over $\R$ and take nonnegative square
roots. The longest side is strictly shorter than $1+H$ since $2H>0$.
\end{proof}

The Lean proofs of (A) and (B) supply \texttt{Graham.Inputs}~$\R$, and
\texttt{Graham.placements} then gives the signed placements in
Theorem~\ref{thm:main}. Lemma~\ref{lem:meas} is
\texttt{Graham.Full.measurable}, which passes from a Borel
representative to the given coloring.

\subsection{Local statements}
The lemmas below isolate steps of the proof. Each has a
Lean proof in the companion, whose guide gives the declarations and
the definitions used here. In the ordered calculations one may work
over any linearly ordered commutative ring unless real weights are specified.

The clipping estimate controls the difference between the half and
near-one ramps in B.3. Take $d=\delta$ and let $a,b,c$ be the densities of
the three colors at a point. After division by $2d$ the conclusion reads
\[
 0\le g(a)-e(a)\le\bigl(l(b)+g(a)+g(c)-1\bigr)+\bigl(l(c)+g(a)+g(b)-1\bigr).
\]
The lemma states this without division.
\begin{lemma}[Clipping]\label{lem:clip}
Let $0<d$, $6d<1$ and $a+b+c=1$.
Write $[x]$ for projection onto $[0,2d]$. Put
$u=[2a-(1-d)]$, $e=[2a-(2-2d)]$, $v=[2b]$,
$w=[2c]$, $i=[2b-(1-d)]$ and $j=[2c-(1-d)]$.
Then $0\le u-e\le(v+u+j-2d)+(w+u+i-2d)$.
\end{lemma}

Section~2.1 and Appendix~B.2 use the two spindle bounds.
\begin{lemma}[Spindle weights]\label{lem:spindle}
Let $\tau=4/7$ or $\tau=3/5$. Give the vertices of the spindle in
Figure~\ref{fig:graph} real weights in $[0,1]$.
Assume adjacent positive weights sum to at most $\tau$.
The total is at most $7\tau/2$. For $\tau=3/5$ equality forces every
weight to be $3/10$.
\end{lemma}

The bound can also be seen by hand. For each vertex the other vertices not adjacent to
it form a clique of size at most three. Two weights above $\tau$ leave every other
weight zero. One such weight leaves at most $3\tau/2$ elsewhere by
the clique inequalities. Otherwise all edge sums are at most $\tau$,
so with $w_i$ the weight at $v_i$ and $w_{ij}=w_i+w_j$ we have
\[
 \sum_i w_i=\tfrac12(w_{12}+w_{23}+w_{31})+w_{04}+w_{56}
 \le 3\tau/2+2\tau.
\]
For $\tau=3/5$ equality forces $w_1=w_2=w_3=3/10$, then $w_0\le3/10$
and $w_4\ge3/10$. Since $w_{56}=3/5$ and $w_{45},w_{46}\le3/5$,
all weights equal $3/10$.

The next check gives the contradiction in Section~2.1 after averaging
as in B.3. Write $S_t(a,b,c,d,e,f)$ for a stage from the three current
presences $Q=(a,b,c)$ to the next three $N=(d,e,f)$. This means that
$5t=3$ and there is a triple $M$ with
\[
 S_i=Q_i+\sum_{j\ne i}M_j-1\ge0\quad(i=1,2,3),\qquad
 S_{\rm tot}=\sum_i S_i ,
\]
satisfying the following conditions for each color separately.

Suppress the color index on $Q,M,N$. There must be a nonempty family
of trials and a number $r\le S_{\rm tot}$. Each trial gives seven spindle
weights $h_0,\ldots,h_6\le1$ of sum $s$ and three numbers $n,m,q$ with
$n\le h_0$ and $5q\ge2$. Say $x,y$ satisfy the bound $b$ if $x=0$ or
$y=0$ or $x+y\le b$. The pairs $(h_0,h_1)$ and $(n,m)$ must satisfy
the bound $1-q$. The weights at the ends of every other spindle edge
must satisfy the bound $t$. Finally, the four trial quantities
\[
 10s,\quad 5q,\quad 10m,\quad n-h_0
 \qquad\text{are balanced about}\qquad
 70M,\quad 5N,\quad 10Q,\quad -r
\]
respectively. Balanced means constant at the indicated value or
attaining values strictly on both sides of it across the trials.
\begin{lemma}[Three successive stages]\label{lem:stages}
Suppose three consecutive transitions satisfy the stage conditions
above, with the same $t$. That is, $S_t(a,b,c,d,e,f)$, $S_t(d,e,f,g,h,i)$
and $S_t(g,h,i,j,k,l)$ hold. Then $5a\le2$ is impossible.
\end{lemma}

Finite spanning in C.6 uses this grid argument. Here $P$ is a set, and
$P(y)$ means $y\in P$.
\begin{lemma}[Grid cover]\label{lem:grid}
Let $T_a$ be commuting integer actions and let $P$ meet each
orbit in an interval of integer times. For a list of directions $D$,
form the test list recursively. Start with the identity for the empty
list. On prepending $a$, replace a list of length $n$ by all
$w\circ T_a^{\pm k}$ for entries $w$ and $0\le k\le n$, retaining
multiplicities. If for every test $w$ some $a$ in $D$ satisfies
$P(T_a w x)$, then $P(x)$.
\end{lemma}

This is the spanning statement of C.6. For the algebraic closure of $\Q(x)$, $x$ real,
it is Plasma AI's template property \cite{Plasma}.
\begin{lemma}[Finite spanning]\label{lem:span}
Let $E$ be a complex subfield containing $i$ and let
$(q_j)$ be a nonempty finite family of elements of $E$ of modulus one.
There is a finite set $S$ of elements of $E$ of modulus one such that
for every assignment of indices $f$ on $S$, the rational span of
$\{q_{f(s)}s:s\in S\}$ contains both $1$ and $i$.
\end{lemma}

For the doubling calculation in D.2 we write the group of rotations
additively. The proof uses only the group laws, the additive laws in
characteristic two, commutativity of multiplication, the unit law,
distributivity and cancellation of a nonzero multiplier.
\begin{lemma}[Fourth powers]\label{lem:fourth}
Let $U$ be an abelian group and $\Omega$ a commutative domain of
characteristic two. Fix maps $u:U\to U$ and $z:U\to\Omega$. Say that
$q:U\to\Omega$ satisfies the chord identity if
\[
 q(y-u(r))q(y+r)^2=q(y)^2q(y+r+u(r))\qquad(y,r\in U).
\]
Assume $z$ satisfies the chord identity and $1+z$ satisfies the chord
identity, with addition pointwise. For all $a,x\in U$, if $z(a)\ne z(x)$,
then $z(a)^4=z(a)$.
\end{lemma}

In E.1 two corners of a rectangle are full, with the same probabilities
$(u,w,v)$. In a suitable order of the colors the other two have
$(0,1-w,w)$ and $(1-u,0,u)$. After rearranging, each equation below computes the probability
of a pair of colors in two ways, using that the color of a full corner
appears at exactly one other corner. In the first, one full corner has the third
color and the corner with $(0,1-w,w)$ has the second. In the second, the
two corners that are not full both have the third color.
\begin{lemma}[Two full corners]\label{lem:weights}
Suppose $u>0$, $v>0$, $u+w+v=1$,
$v(1-w)=v(1-u)$ and $wu+uv+wv=uw+wu$.
Then $5u=5w=2$, $5v=1$ and $(1-w)^2<2w(1-w)$.
\end{lemma}

The four rows test the uniform case of the adjacent-corner argument
in E.1.
\begin{lemma}[Four rows]\label{lem:ladder}
Consider four rows of two sites, colored with three colors.
Suppose each pair of consecutive rows contains two colors twice each.
Count unordered pairs of sites of the same color in different rows.
If the first row has two different colors, there are at least twelve
such pairs. If it is constant, there is at least one.
\end{lemma}

This is the rounding step of E.1. The colors are numbered from zero in this lemma.
\begin{lemma}[Rounding under a fixed law]\label{lem:round}
Let $E$ be a complex subfield, $z\in E$, $z=iH$ for real
$H\ne0$. On one probability space give each site in $E$ a
measurable random color in $\{0,1,2\}$, with independence at
each pair of distinct sites. For every triple $a,a+s,a\pm zs$ in
$E$ with $|s|=1$, assume the colors are never all equal and
no one color has probability $1/2$ at all three sites.
Round the three marginal probabilities at each site by the ordered
rule of Appendix~E. For $x,t\in E$ with $|t|=1$, no three of
$x,x+t,x+zt,x+t+zt$ have the same rounded color.
\end{lemma}

This compactness step gives the finite witnesses in Section~1.
\begin{lemma}[Finite extraction]\label{lem:extract}
Let a family of triples in a set be given. Suppose every
three-coloring of the set makes some triple in the family monochromatic.
There is a finite subset such that every three-coloring of the set
makes some triple of the family in that subset monochromatic.
\end{lemma}

\begin{proof}
In the compact product of the three-point color spaces, the colorings
making any one specified triple monochromatic form an open set. Take
a finite subcover and collect all the sites in its triples.
\end{proof}
\end{appendices}

\end{document}